\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.86in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,63,100}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Uniform spectral profiles and two-term trace laws for time-frequency localization operators on sets of finite perimeter},pdfauthor={Yihan Zhu}}
\usepackage[noabbrev]{cleveref}

\crefname{section}{Section}{Sections}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\crefname{prop}{Proposition}{Propositions}
\crefname{cor}{Corollary}{Corollaries}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\cS}{\mathcal S}
\newcommand{\cH}{\mathcal H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\per}{\operatorname{Per}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\as}{a_R}
\newcommand{\bs}{b_R}
\newcommand{\NN}{N_R}
\newcommand{\GG}{G_\nu}
\newcommand{\qq}{q_\nu}
\newcommand{\qplus}{q^+_\nu}
\newcommand{\ofnu}{\diff\rho(\nu)}
\newcommand{\wt}{\mathcal M}
\newcommand{\sz}{\mathcal B}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Uniform spectral profiles on sets of finite perimeter]{Uniform spectral profiles and two-term trace laws\\
for time-frequency localization operators\\on sets of finite perimeter}
\author{Yihan Zhu}
\date{1 January 2027}
\subjclass[2020]{Primary 47G30. Secondary 47B35, 42C15, 28A75}
\keywords{Time-frequency localization, finite perimeter, spectral asymptotics,
quantiles, Szeg\H{o} formula, short-time Fourier transform}
\begin{document}
\begin{abstract}
We determine the ordered eigenvalues of time-frequency localization operators
on dilates of a set of finite volume and finite perimeter, up to an error tending
uniformly to zero. For every normalized $L^2$ window, the profile is the
generalized inverse of the mean directional quantile, with directions weighted by
the reduced boundary. We compute the lengths of flat portions from gaps in the directional
densities. A finite first moment of the squared ambiguity
function is necessary and sufficient for a finite boundary term for every
$C^1$ trace test vanishing at zero. For the Gaussian, the scale is the
variational perimeter. For compact regular closed planar sets with Ahlfors regular boundary,
using topological boundary length instead can give limiting uniform
errors arbitrarily close to $1/2$.
\end{abstract}
\maketitle

\section{The spectral transition}\label{sec:intro}
A time-frequency localization operator measures how much of a signal lies
in a prescribed region of phase space. On a large region its spectrum
consists mostly of values close to one or zero. The transition between the
two determines how many modes are sensitive to a change in the detection
threshold. We study both its width and its shape.

Two distinctions matter here. First, the operator depends only on the
region up to null sets. Its boundary scale should share this invariance.
Second, uniform accuracy for individual eigenvalues need not control a
sum over all eigenvalues. We will see that a window with merely finite
energy always has a limiting profile, even when the trace variance grows
faster than the boundary scale.

\subsection{Conventions and statement}
Let $d\ge1$, $D=2d$, and $g\in L^2(\R^d)$ with $\norm{g}_2=1$.
For $z=(u,\xi)\in\R^D$ use the Weyl shift
\[
  g_z(t)=e^{2\pi i\xi\cdot(t-u/2)}g(t-u),\qquad V_g h(z)=\ip{h}{g_z},
\]
with scalar product linear in its first argument. Write $\Pi_z^g h=\ip{h}{g_z}g_z$.
For a measurable set $B$ of finite volume define
\[
 A_B^g=\int_B\Pi_z^g\diff z=V_g^*\ind_B V_g .
\]
Translation and modulation are strongly continuous, so the first integral
exists in trace norm. Plancherel in $\xi$ followed by integration in $u$
gives $\norm{V_g h}_2=\norm h_2\norm g_2$. Thus $A_B^g$ is a positive
trace-class contraction with trace $|B|$.

Throughout, $E\subset\R^D$ is measurable,
$0<|E|<\infty$ and $P=\per(E)=|D\ind_E|(\R^D)<\infty$.
No boundedness is required. The isoperimetric inequality gives $P>0$.
With $\nu_E$ the outer unit normal on the reduced boundary, let
\[
 \rho=(\nu_E)_\#\big(P^{-1}\cH^{D-1}\!\restriction\partial^*E\big),
 \qquad \as=R^D|E|,\qquad \bs=R^{D-1}P.
\]
Here $\rho$ is a probability measure by the structure theorem for sets of
finite perimeter \cite[Ch.~3]{AFP}. Write $A_R=A^g_{RE}$ and denote its
eigenvalues, listed in nonincreasing order with multiplicity and padded with
zeros if necessary, by $\lambda_k(R)$, $k\ge1$.

To each unit direction $\nu$ associate a probability density $p_\nu$.
Choose an orthogonal symplectic map $U$ sending the first position vector
$e_1$ to $\nu$. With $\mu$ denoting a metaplectic lift, set
\begin{equation}\label{eq:density}
 h=\mu(U)^{-1}g,\quad
 p_\nu(s)=\int_{\R^{d-1}}|h(s,t')|^2\diff t',\qquad
 \GG(s)=\int_s^\infty p_\nu(t)\diff t .
\end{equation}
In dimension one the first integral means $|h(s)|^2$.
We verify independence of the choice of $U$ in \cref{sec:tails}.
At an interior level $0<\delta<1$ write
\begin{equation}\label{eq:quantiles}
 \qq(\delta)=\inf\{s:\GG(s)\le\delta\},\quad
 \qplus(\delta)=\sup\{s:\GG(s)\ge\delta\},\quad
 C(\delta)=\int \qq(\delta)\ofnu .
\end{equation}
The level set of $\GG$ is $[\qq(\delta),\qplus(\delta)]$.
The order of the two operations in the next formula matters. One averages
the quantiles before taking the inverse.

\begin{theorem}[Uniform profile]\label{th:profile}
For every normalized $g\in L^2(\R^d)$, $C$ is finite, strictly decreasing
and right continuous on $(0,1)$. The function
\begin{equation}\label{eq:F}
 F(s)=\sup\big(\{0\}\cup\{\delta\in(0,1): C(\delta)>s\}\big)
\end{equation}
is continuous and nonincreasing, with limits $1$ at $-\infty$ and $0$ at
$+\infty$. As $R\to\infty$,
\begin{equation}\label{eq:profile}
 \sup_{k\ge1}\left|\lambda_k(R)-F\left(\frac{k-\as}{\bs}\right)\right|\longrightarrow0 .
\end{equation}
For $\NN(\delta)=\#\{k:\lambda_k(R)>\delta\}$, at every continuity point of $C$,
\begin{equation}\label{eq:count}
 \NN(\delta)=\as+\bs C(\delta)+o(\bs).
\end{equation}
At every interior level, including discontinuities,
\begin{equation}\label{eq:flat}
 F^{-1}(\{\delta\})=[C(\delta),C(\delta-)],\qquad
 C(\delta-)-C(\delta)=\int(\qplus(\delta)-\qq(\delta))\ofnu .
\end{equation}
If $\sup_\nu\norm{p_\nu}_\infty\le M<\infty$, then $F$ is $M$-Lipschitz.
\end{theorem}

The second theorem specifies the extra condition for summing the spectral
transition. Define the extended nonnegative integral
\[
 \wt(g)=\int_{\R^D}|z|\,|V_gg(z)|^2\diff z .
\]
\begin{theorem}[Trace law and moment criterion]\label{th:trace}
For every window as in \cref{th:profile},
\begin{equation}\label{eq:var}
 \lim_{R\to\infty}\frac{\tr(A_R-A_R^2)}{\bs}
   =\int\!\int_\R \GG(s)(1-\GG(s))\diff s\ofnu .
\end{equation}
This limit is finite if and only if $\wt(g)<\infty$. In that case, let
$f\in C[0,1]$ satisfy $f(0)=0$ and
\begin{equation}\label{eq:class}
 \sup_{0<t<1}\frac{|f(t)-tf(1)|}{t(1-t)}<\infty .
\end{equation}
Then
\begin{align}
 \tr f(A_R)&=\as f(1)+\bs\sz_g(f)+o(\bs),\label{eq:trace}\\
 \sz_g(f)&=\int\!\int_\R \big(f(\GG(s))-f(1)\GG(s)\big)\diff s\ofnu .\notag
\end{align}
In particular a finite second coefficient for every $C^1$ test vanishing
at zero is equivalent to $\wt(g)<\infty$.
\end{theorem}
The necessity in the last assertion uses just $f(t)=t(1-t)$.
For instance, in $d=1$ the unit window $\ind_{[0,1]}$ has infinite moment.
For $0<u<1/2$ the squared overlap is
$\sin^2(\pi(1-u)\xi)/(\pi\xi)^2$, whose integral against $|\xi|$ diverges.
Thus \eqref{eq:profile} can hold while the left side of \eqref{eq:var}
tends to infinity.

\subsection{Relation to earlier work}
Oldfield \cite[Theorem~2.4, Corollary~2.5 and \S2.4]{Old} obtained the
directional two-term formula and regular-level counts for smooth boundaries,
with more general symbols and stronger remainder estimates under his
hypotheses. His thesis \cite{OldThesis} also covers certain piecewise
$C^2$ Lipschitz geometries. We use the finite-set dilation theorem of
Kiderlen and Rataj \cite[Theorem~1.1]{KR} to treat arbitrary finite perimeter.
The two-shift case is the covariogram formula of Galerne \cite{Galerne}.

Halvdansson \cite[Conjecture~2.6]{Hal} proposed a uniform planar Gaussian
profile at the scale $\cH^1(\partial E)$ with error $O(R^{-1})$.
Camper and Guan \cite[Theorems~1.2, 1.3 and 3.12]{CG} disproved that rate,
proved qualitative convergence for their examples and for $C^2$ boundaries,
and related counts, traces and strictly decreasing profiles. We allow flat
parts in the profile. In \cref{sec:example} we give a regular closed example
where even convergence at the proposed scale fails.

The moment $\wt$ occurs in the accumulated spectrogram estimates of
Abreu, Pereira and Romero \cite[Theorem~1.5]{APR}. Abreu, Pereira, Romero
and Torquato \cite[Theorems~5.6 and 5.8]{APRT} obtained variance bounds
for Weyl--Heisenberg ensembles. In the planar Gaussian case the variance
limit is already contained in the infinite Ginibre result of Levi, Marzo
and Ortega-Cerd\`a \cite[Theorem~2.8 in the preprint]{LMO}.
See also Lin \cite{Lin} on nonlocal energies and rough domains.
Our focus is the ordered spectrum for arbitrary windows, the role of gaps,
and the distinction between uniform convergence and convergence of traces.

\section{Directional tails, inversion and stability}\label{sec:tails}

For a Schwartz window the Wigner distribution is
\[
 W_g(u,\xi)=\int_{\R^d}g(u+v/2)\overline{g(u-v/2)}
                 e^{-2\pi i\xi\cdot v}\diff v .
\]
It is real, Schwartz and has integral one. The orthogonal symplectic group
is isomorphic to $U(d)$ and acts transitively on the unit sphere. Metaplectic
covariance gives $W_h(z)=W_g(Uz)$ for the window in \eqref{eq:density}.
Integrating first in frequency gives the position marginal $|h|^2$.
Consequently
\begin{equation}\label{eq:radon}
 p_\nu(s)=\int_{\nu^\perp}W_g(s\nu+w)\diff w .
\end{equation}
For these covariance identities see \cite[Chs.~1 and 4]{Folland}. Formula \eqref{eq:radon} makes the density
independent of the lift and the rotation. Local orthogonal coordinates
and Schwartz decay give joint continuity and uniform rapid decay in $s$.
In particular $M=\sup_{\nu,s}p_\nu(s)<\infty$.

For general normalized $g,\widetilde g\in L^2$ use the same lift for both.
Cauchy--Schwarz and unitarity give
\begin{equation}\label{eq:perturb}
 \sup_\nu \norm{p_\nu^g-p_\nu^{\widetilde g}}_1
 \le 2\norm{g-\widetilde g}_2 .
\end{equation}
Indeed the left side is bounded by the supremum of
$\norm{|h|^2-|\widetilde h|^2}_1$. Approximation by normalized Schwartz
windows now proves independence in $L^1$ and joint continuity of the tails,
which approach their endpoint values uniformly in direction. We use
\eqref{eq:density} for these windows, without requiring an absolutely
integrable Wigner distribution.

\begin{lemma}[Level sets and stability]\label{lem:inverse}
The assertions about $C$ and $F$ in \cref{th:profile} hold for any family
of continuous nonincreasing probability tails, measurable in the direction,
with uniform limits at infinity. For two such families with the same
direction measure,
\begin{equation}\label{eq:stable}
 \norm{F-\widetilde F}_\infty
 \le\sup_{\nu,s}|\GG(s)-\widetilde G_\nu(s)|.
\end{equation}
\end{lemma}
\begin{proof}
Uniform tails bound both endpoints of the level set uniformly for $\delta$
in any compact subinterval of $(0,1)$. The relations
\[
 s<\qq(\delta)\ \Longleftrightarrow\ \GG(s)>\delta,\qquad
 s>\qplus(\delta)\ \Longleftrightarrow\ \GG(s)<\delta
\]
imply measurability. Since $\GG(\qq(\delta))=\delta$, the left quantile
is strictly decreasing. As a threshold decreases to $\delta$ its left
quantile increases to $\qq(\delta)$, and as it increases to $\delta$ the
left quantile decreases to $\qplus(\delta)$. Both statements follow by
testing points strictly outside the level interval and using continuity.
Dominated convergence gives the right continuity and the left limit of $C$.

For $0<\delta<1$ right continuity and strict decrease imply
\[
 F(s)>\delta\ \Longleftrightarrow\ s<C(\delta),\qquad
 F(s)<\delta\ \Longleftrightarrow\ s>C(\delta-).
\]
For the second equivalence, when $s>C(\delta-)$ some $u<\delta$ has
$C(u)<s$, whereas $s\le C(\delta-)$ gives $C(u)>s$ for every $u<\delta$.
This proves \eqref{eq:flat}. In particular $F$ takes every interior
value, so monotonicity precludes jumps and gives the asserted limits.
If the tails are $M$-Lipschitz, then
$v-u\le M(C(u)-C(v))$ for $0<u<v<1$. For $s<t$ and
$F(t)<u<v<F(s)$ the last difference is at most $t-s$.
Approaching the two end values proves the Lipschitz bound.

Let the right side of \eqref{eq:stable} be $\eta$. For $v-u>\eta$,
$0<u<v<1$, we have
$\GG(\widetilde q_\nu(u))\le u+\eta<v$.
Hence $C(v)\le\widetilde C(u)$. If $F(s)>\widetilde F(s)+\eta$, choose
$\widetilde F(s)<u<v<F(s)$ with $v-u>\eta$. This forces
$s<C(v)\le\widetilde C(u)\le s$. Interchanging the families completes
the proof.
\end{proof}

\begin{prop}[Counting and ordering]\label{prop:inversion}
Let the rows of an array be nonincreasing summable sequences in $[0,1]$.
For $\bs>0$, $\bs\to\infty$, $\as/\bs\to\infty$ and $C,F$ as above,
\eqref{eq:profile} is equivalent to \eqref{eq:count} at all continuity
points of $C$.
\end{prop}
\begin{proof}
Write $s_k=(k-\as)/\bs$ and $T_R(u)=(\NN(u)-\as)/\bs$.
Fix $\eps>0$. Every interval $[x,y]\subset[0,1]$ of length at least
$\eps$ contains two continuity points $x<u<v<y$, since the exceptional
set is countable. A finite list of such pairs suffices, by covering the
compact set of $(x,y)$ with $y-x\ge\eps$ in the unit square by the open
sets $x<u$, $v<y$. With \eqref{eq:count}, eventually for all listed pairs
\[
 T_R(u)>C(v),\qquad T_R(v)<C(u).
\]
If $\lambda_k<u<v<F(s_k)$ then $s_k>T_R(u)$ and $s_k<C(v)$.
If $F(s_k)<u<v<\lambda_k$ then $s_k>C(u)$ and $s_k\le T_R(v)$.
Both alternatives are impossible. This single finite test controls every rank.

Conversely fix $0<u<\delta<v<1$. Once the uniform error is smaller than
$\min(\delta-u,v-\delta)$, every rank with $s_k<C(v)$ is counted at
$\delta$, and every counted rank satisfies $s_k<C(u)$. Counting positive
integers gives, for large $R$,
\[
 C(v)-1/\bs\le T_R(\delta)\le C(u).
\]
At continuity levels let $u\uparrow\delta$ and $v\downarrow\delta$.
At jumps this argument only bounds the lower and upper limits by
$C(\delta)$ and $C(\delta-)$, respectively.
\end{proof}

\section{The boundary coefficient for Schwartz windows}\label{sec:power}

For this section suppose $g\in\cS(\R^d)$. We first derive the trace
asymptotic for powers by keeping all relative positions in a product
of rank-one projectors. This separates the geometry of $E$ from a
half-space calculation that depends only on the window.

\begin{lemma}[Finite shifts]\label{lem:shifts}
For $a_1=0,a_2,\ldots,a_m\in\R^D$ set $w_\nu(a)=\max_i a_i\cdot\nu$.
Then
\begin{equation}\label{eq:shifts}
 \frac{|RE|-\left|\bigcap_{i=1}^m(RE-a_i)\right|}{\bs}
 \longrightarrow \int w_\nu(a)\ofnu .
\end{equation}
The quotient lies between $0$ and $\tfrac12\sum_i|a_i|$ for every $R>0$.
\end{lemma}
\begin{proof}
Choose a Borel representative of $E$. For $A=E^c$, $Q=\{-a_i:1\le i\le m\}$
and $\eps=R^{-1}$, the numerator divided by $R^D$ equals
$|(A+\eps Q)\setminus A|$. Apply \cite[Theorem~1.1]{KR} to this
volume increment. Their finite-perimeter convention permits the complement
of a finite-volume set. The outer normal of $A$ is $-\nu_E$ almost
everywhere for the perimeter measure, and the support function of $Q$
at $-\nu_E$ is $w_{\nu_E}(a)\ge0$. This gives \eqref{eq:shifts}.
For the bound, use the union estimate. Each lost set
$E\setminus(E-y)$ has measure $\tfrac12\norm{\ind_E(\cdot+y)-\ind_E}_1$
by translation invariance. The norm is at most $P|y|$, by smoothing
$\ind_E$, integrating a directional derivative and passing to the $L^1$ limit.
\end{proof}

\begin{prop}[Cyclic moments]\label{prop:moments}
For every integer $m\ge1$,
\[
 \lim_{R\to\infty}\frac{\tr A_R^m-\as}{\bs}
 =\int\!\int_\R\big(\GG(t)^m-\GG(t)\big)\diff t\ofnu .
\]
\end{prop}
\begin{proof}
The case $m=1$ is the trace identity. For $m\ge2$ write
$a=(a_2,\ldots,a_m)$, $a_1=0$, and
$K_m^g(a)=\tr(\Pi_{a_1}^g\cdots\Pi_{a_m}^g)$.
Simultaneously translating the centers conjugates the projectors by the
same unitary. The phases of the Weyl shifts cancel in each projector.
The absolute value of the cyclic product is bounded by
\[
 \prod_{i=1}^{m-1}|V_gg(a_{i+1}-a_i)| .
\]
Here one drops the closing factor, of modulus at most one. The transform
$V_gg$ is Schwartz, so the displayed majorant has rapid decay in the
successive differences. These are invertible linear coordinates. Thus
\[
 \int |K_m^g(a)|\big(1+\textstyle\sum_i |a_i|\big)\diff a<\infty,
 \qquad \int K_m^g(a)\diff a=1 .
\]
For the second identity integrate out one projector at a time using the
weak resolution of the identity. Absolute convergence justifies each
step. Expanding the trace-norm integrals and setting $a_i=z_i-z_1$ gives
\begin{equation}\label{eq:cycle}
 \tr A_R^m=\int K_m^g(a)\left|\bigcap_{i=1}^m(RE-a_i)\right|\diff a .
\end{equation}
Subtract $\as$ using the unit mass. By \cref{lem:shifts}, dominated
convergence and Fubini give the limit $\int c_m(g,\nu)\ofnu$ with
\begin{equation}\label{eq:cm}
 c_m(g,\nu)=-\int K_m^g(a)w_\nu(a)\diff a .
\end{equation}
The kernel can be complex. The bound above applies before taking its real
part.

Rotate by $U$ as in \eqref{eq:density}. Covariance gives
$K_m^g(Ua)=K_m^h(a)$, where $Ua$ denotes simultaneous rotation.
Hence $c_m(g,\nu)=c_m(h,e_1)$. For the half-space
$H=\{(u,\xi):u_1<0\}$ define $A_H^h=V_h^*\ind_H V_h$.
Plancherel in the frequency variables makes this operator multiplication
by
\[
 \int_{u_1<0}|h(t-u)|^2\diff u=\int_{v_1>t_1}|h(v)|^2\diff v=\GG(t_1).
\]
For $s<0$ put $z=se_1$ in phase space and $w=w_{e_1}$.
The matrix element of the $(m-1)$st power at $h_z$ gives
\begin{equation}\label{eq:cut}
 \int_{s+w(a)<0} K_m^h(a)\diff a
 =\ip{(A_H^h)^{m-1}h_z}{h_z}
 =\int_\R \GG(t)^{m-1}p_\nu(t-s)\diff t .
\end{equation}
Indeed, expand first over $H$ intersected with growing balls. The
multiplication operators on phase space converge strongly, so the
compressed contractions and their fixed powers do as well. The relative
kernel bound permits passage to the limit on the integral side.

Subtract one in \eqref{eq:cut} and integrate in $s<0$. For fixed $a$ the
excluded interval has length $w(a)$, and $\int w|K_m^h|<\infty$. On the
right the centered integrand has one sign. Consequently
\begin{align*}
 c_m(g,\nu)
 &=\int_{s<0}\!\int_\R(\GG(t)^{m-1}-1)p_\nu(t-s)\diff t\diff s\\
 &=\int_\R(\GG(t)^{m-1}-1)\GG(t)\diff t ,
\end{align*}
since $\int_{s<0}p_\nu(t-s)\diff s=\GG(t)$. This proves the formula
with the outer-normal convention.
\end{proof}

\subsection{From moments to counts}\label{sec:counts}
For continuous $f$ with $f(0)=0$ and one-sided derivatives at both
endpoints, the quotient
\[
 Q_f(t)=\frac{f(t)-tf(1)}{t(1-t)}
\]
extends continuously to $[0,1]$. Approximate $Q_f$ within $\eps$ by a
polynomial $p$ and replace $f$ by $tf(1)+t(1-t)p(t)$. The absolute
trace error is at most $\eps\tr(A_R-A_R^2)$, which is $O(\eps\bs)$ by
\cref{prop:moments}. The error in the coefficient is at most
$\eps\int\!\int \GG(1-\GG)\diff s\ofnu<\infty$ by uniform rapid
decay of the density. Letting $\eps\downarrow0$ proves \eqref{eq:trace}
for these tests.

For $J_\delta(t)=\ind_{\{t>\delta\}}$ the corresponding directional
coefficient is
\begin{equation}\label{eq:step}
 \int_\R(J_\delta(\GG(s))-\GG(s))\diff s
 =\qq(\delta)-m_\nu,\qquad m_\nu=\int_\R t p_\nu(t)\diff t .
\end{equation}
Indeed $J_\delta(\GG(s))=\ind_{\{s<\qq(\delta)\}}$, while the integral
of $\GG(s)-\ind_{\{s<0\}}$ is $m_\nu$ by the positive and negative
tail formulas. Averaging removes the mean term. By
\eqref{eq:radon}, $m_\nu=\nu\cdot\int zW_g(z)\diff z$, and
$\int\nu\ofnu=0$. To see the latter identity even for unbounded $E$,
test the Gauss--Green formula with a constant vector times a smooth cutoff
equal to one on the ball of radius $T$, supported in the ball of radius
$2T$ and with gradient $O(1/T)$. The volume integral is $O(|E|/T)$,
and dominated convergence applies to the boundary integral.

Choose continuous ramps $f_-,f_+$, constant near the endpoints, with
$J_{\delta+\eta}\le f_-\le J_\delta\le f_+\le J_{\delta-\eta}$ for
small $\eta>0$. All these functions equal one at $1$. Comparing their
traces, then using \eqref{eq:step} to compare coefficients, gives
\[
 C(\delta+\eta)\le\liminf_{R\to\infty}T_R(\delta)
 \le\limsup_{R\to\infty}T_R(\delta)\le C(\delta-\eta).
\]
This proves \eqref{eq:count} at continuity points. \Cref{prop:inversion}
gives \eqref{eq:profile} for Schwartz windows.

\section{Arbitrary windows and the trace threshold}\label{sec:l2}

\begin{proof}[Completion of the proof of \cref{th:profile}]
For normalized windows $g,\widetilde g$ we have
$\norm{V_g-V_{\widetilde g}}=\norm{g-\widetilde g}_2$.
Expanding the difference of the two compressions of $\ind_B$ gives
\begin{equation}\label{eq:spectral-stability}
 \sup_{k\ge1}|\lambda_k(A_B^g)-\lambda_k(A_B^{\widetilde g})|
 \le\norm{A_B^g-A_B^{\widetilde g}}\le 2\norm{g-\widetilde g}_2
\end{equation}
by the min--max principle. This estimate is independent of $B$.
Equations \eqref{eq:perturb} and \eqref{eq:stable} give the same upper
bound for the distance between the two profiles. Take $B=RE$ and fix a
normalized Schwartz approximant $\widetilde g$. The limit superior of the
error in \eqref{eq:profile} is at most $4\norm{g-\widetilde g}_2$.
Letting $\widetilde g\to g$ proves uniform convergence. The converse part
of \cref{prop:inversion} gives the count formula.
\end{proof}

\subsection{A nonnegative formula for the variance}
Set $d\gamma_g(z)=|V_gg(z)|^2\diff z$, a probability measure, and define
\[
 D_R(z)=\frac{|RE|-|RE\cap(RE-z)|}{\bs},
 \qquad D_E(z)=\int(z\cdot\nu)_+\ofnu .
\]
The trace of the product of two rank-one projectors is their squared
overlap. Expanding $\tr A_R^2$ therefore yields the exact identity
\begin{equation}\label{eq:covar}
 \frac{\tr(A_R-A_R^2)}{\bs}=\int D_R(z)\diff\gamma_g(z).
\end{equation}
The two-shift case of \cref{lem:shifts} gives $D_R\to D_E$ pointwise and
$0\le D_R(z)\le |z|/2$.

\begin{lemma}\label{lem:comparability}
There is a constant $c_E>0$ such that
$c_E|z|\le D_E(z)\le |z|/2$ for every $z\in\R^D$.
\end{lemma}
\begin{proof}
Since $\int\nu\ofnu=0$, we have $2D_E(z)=\int|z\cdot\nu|\ofnu$.
If this vanishes for a unit vector $z$, the distributional derivative
$z\cdot D\ind_E$ is zero. Convolving with a nonnegative smooth compactly
supported function of integral one gives a smooth $L^1$ function constant
on every line parallel to $z$. Such a function vanishes identically,
contradicting its integral $|E|$. The lower bound follows from continuity
on the compact unit sphere and positive homogeneity. The upper bound
follows from $|z\cdot\nu|\le |z|$.
\end{proof}

Dominated convergence in \eqref{eq:covar} applies for finite $\wt(g)$.
Otherwise \cref{lem:comparability} and Fatou's lemma along every sequence
$R\to\infty$ give divergence to $+\infty$. In either case the limit is
$\int D_E\diff\gamma_g$. For a fixed $\nu$, rotate using \eqref{eq:density}.
The covariance of Weyl shifts gives $|V_gg(Uz)|=|V_hh(z)|$. Plancherel
and Tonelli now give
\begin{align}
 \int(z\cdot\nu)_+\diff\gamma_g(z)
 &=\int_{\R^d}\!\int_{\R^d}(u_1)_+ |h(t)|^2|h(t-u)|^2\diff t\diff u \notag\\
 &=\iint_{\R^2}(x-y)_+p_\nu(x)p_\nu(y)\diff x\diff y \notag\\
 &=\int_\R\GG(s)(1-\GG(s))\diff s .\label{eq:tonelli}
\end{align}
For the first identity the product $h(t)\overline{h(t-u)}$ belongs to
$L^2(\diff t)$ for almost every $u$, since the integral of its squared
modulus over both variables is one. For the last identity integrate the
indicator of $y\le s<x$ in $s$. Averaging \eqref{eq:tonelli} proves
\eqref{eq:var}, including the infinite case.

\subsection{Recovery of the trace from counts and variance}
On the open interval $(0,1)$ introduce the locally finite measures
\[
 \sigma_R=\frac1{\bs}\sum_{0<\lambda_k(R)<1}\delta_{\lambda_k(R)},
 \qquad
 \sigma(B)=\int\!\int_\R\ind_B(\GG(s))\diff s\ofnu .
\]
Uniform tail control gives local finiteness of $\sigma$.
For $0<u<v<1$ we have
\begin{equation}\label{eq:interval}
 \sigma((u,v])=C(u)-C(v),\qquad
 \sigma_R((u,v])=T_R(u)-T_R(v).
\end{equation}
Indeed, the directional inverse image of $(u,v]$ is
$[\qq(v),\qq(u))$. The endpoints in this formula account for the atoms
created by gaps. Thus $\sigma_R$ converges vaguely to $\sigma$.
For clarity, enclose a compactly supported continuous test in an interval
with regular endpoints, then approximate it by step functions on a fine
partition with regular endpoints. The masses of the enclosing interval
are bounded by \eqref{eq:interval}, so uniform approximation suffices.

Assume $\wt(g)<\infty$ and put $w(t)=t(1-t)$. The finite measures
$w\sigma_R$ converge vaguely to $w\sigma$ and their total masses converge
by \eqref{eq:var}. Therefore their integrals converge against every bounded
continuous function on $(0,1)$. Indeed, choose a continuous compactly
supported cutoff $0\le\chi\le1$ such that $\int(1-\chi)w\diff\sigma$
is small. Convergence of total mass and of the integral of $\chi$ gives
the same control for $\sigma_R$. Apply vague convergence on the support
of $\chi$.

For $f$ satisfying \eqref{eq:class}, $Q_f$ is bounded and continuous in
the open interval, whether or not it has endpoint limits. Since
$f(t)=O(t)$ at zero, the spectral sum is absolutely convergent. The
centered test vanishes at both endpoints, so
\[
 \frac{\tr f(A_R)-f(1)\as}{\bs}
 =\int Q_f w\diff\sigma_R
 \longrightarrow\int Q_f w\diff\sigma=\sz_g(f).
\]
This completes the proof of \cref{th:trace}.

\begin{cor}[Interior tests without a moment condition]\label{cor:interior}
For every normalized $L^2$ window and absolutely continuous $f$ with
$f(0)=0$ and $f'$ supported in a compact subinterval of $(0,1)$,
\[
 \tr f(A_R)=\as f(1)+\bs\int_0^1 f'(\delta)C(\delta)\diff\delta+o(\bs).
\]
\end{cor}
\begin{proof}
Write $f(t)=\int_0^1 J_\delta(t) f'(\delta)\diff\delta$. Only finitely many
eigenvalues meet the support threshold. On the support of $f'$, the
monotone functions $T_R$ are eventually bounded by their values at two
enclosing continuity levels. Apply dominated convergence using
\eqref{eq:count} almost everywhere.
\end{proof}

\section{Examples and uniqueness of the scale}\label{sec:scale}

\subsection{Gaussian, Hermite and squeezed windows}
For a common directional tail $G$, the definition of the quantile gives
$F=G$. For the normalized Gaussian $g_0(t)=2^{d/4}e^{-\pi|t|^2}$,
$W_{g_0}(z)=2^de^{-2\pi|z|^2}$, so that
\begin{equation}\label{eq:gauss}
 p_\nu(s)=\sqrt2\,e^{-2\pi s^2},\qquad
 F(s)=G(s)=\tfrac12\erfc(\sqrt{2\pi}\,s).
\end{equation}
Also $|V_{g_0}g_0(z)|^2=e^{-\pi|z|^2}$. The identity \eqref{eq:tonelli} yields $\int G(1-G)=\int_0^\infty u e^{-\pi u^2}\diff u
=1/(2\pi)$, so the variance coefficient at order $R^{D-1}$ is $P/(2\pi)$.

In dimension $d=1$ metaplectic rotations act on each normalized Hermite
function $g_n$ by a phase \cite[Ch.~4]{Folland}. Its common tail, and
hence its profile, is $\int_s^\infty|g_n(t)|^2\diff t$.

For $S\in\operatorname{Sp}(2d,\R)$, let $g=\mu(S)g_0$. By covariance
$W_g(z)=W_{g_0}(S^{-1}z)$, so $q_\nu(\delta)=|S^T\nu|G^{-1}(\delta)$.
Thus the profile in \eqref{eq:profile} takes the explicit form
\[
 G\!\left(\frac{k-\as}{R^{D-1}P_S(E)}\right),
 \qquad P_S(E)=\int_{\partial^*E}|S^T\nu_E|\diff\cH^{D-1}
               =\per(S^{-1}E).
\]
For the last equality change variables in the distributional derivative
of $\ind_E(S\,\cdot)$ and use $\det S=1$. Its derivative is the
pushforward under $S^{-1}$ of $S^TD\ind_E$, whose variation has precisely
the displayed mass.

\begin{example}[An actual plateau]\label{ex:gap}
In the plane let $E=[0,1]^2$ and take a real even normalized
$g\in C_c^\infty(\R)$ supported on $[-2,-1]\cup[1,2]$, positive in the
interiors of both intervals. In the two position directions the density
$|g|^2$ has median gap $[-1,1]$. In the two frequency directions the
density is $|\widehat g|^2$. Its integral on every nonempty open interval
is positive since $\widehat g$ extends to a nonzero entire function.
Both frequency medians are zero by symmetry. The four weights are $1/4$,
so \eqref{eq:flat} gives
\[
             \{s:F(s)=1/2\}=[-1/2,1/2].
\]
In particular the eigenvalues with rescaled ranks in this interval converge
uniformly to $1/2$ even though the counting argument does not select a second term
at that level.
\end{example}

\begin{prop}[Comparison of profiles]\label{prop:scale}
For any continuous $H:\R\to[0,1]$ and $s_k=(k-\as)/\bs$,
\begin{equation}\label{eq:comp}
 \lim_{R\to\infty}\sup_{k\ge1}|\lambda_k(R)-H(s_k)|
      =\sup_{s\in\R}|F(s)-H(s)|.
\end{equation}
If $H(s)=F(cs+h)$ with $c>0$, the limit vanishes exactly for $c=1$, $h=0$.
\end{prop}
\begin{proof}
By \eqref{eq:profile} the difference between the left-hand supremum before
taking the limit and $\sup_k|F(s_k)-H(s_k)|$ tends to zero. The latter is
bounded above by the right-hand side. Every fixed $s$ is the limit of
grid points since $1/\bs\to0$ and $\as/\bs\to\infty$. Continuity and a
supremum over $s$ give the lower bound. If $F(s)=F(cs+h)$ for all $s$,
the increasing affine bijection preserves each level interval in
\eqref{eq:flat}. It fixes the left endpoints at levels $1/3$ and $2/3$.
These endpoints are distinct, so the bijection is the identity.
\end{proof}

\begin{cor}[Gaussian scale error]\label{cor:gaussian}
For $g_0$ and any $L>0$, the limiting uniform error in replacing $P$ by
$L$ in the Gaussian formula is
\begin{equation}\label{eq:error}
 \mathcal E(L/P)=\sup_{s\in\R}|G((L/P)s)-G(s)|.
\end{equation}
It is zero exactly when $L=P$. In particular, if
$0<\cH^{D-1}(\partial E)<\infty$, the topological scale works precisely
when this measure equals $P$.
\end{cor}
\begin{proof}
Use \cref{prop:scale} with $H(s)=G((P/L)s)$ and change variables.
For completeness $\mathcal E(c)=\mathcal E(1/c)$, and for $c>1$,
\[
 \mathcal E(c)=G(s_*)-G(cs_*),\qquad
 s_*=\sqrt{\frac{\log c}{2\pi(c^2-1)}} .
\]
Indeed $G(-s)=1-G(s)$, and differentiating $G(s)-G(cs)$ for $s>0$ gives
the unique critical point shown above. The difference is positive there
and vanishes at the two ends.
\end{proof}
For a finite-volume set, finiteness of the topological boundary measure
already implies finite perimeter and $P\le\cH^{D-1}(\partial E)$, by
the measure-theoretic boundary criterion \cite[Ch.~3]{AFP}.

\section{A regular closed example with excess boundary}\label{sec:example}

\begin{theorem}\label{th:counter}
For each integer $N\ge1$ there is a compact regular closed planar set
$E_N$ of positive area with Ahlfors $1$-regular boundary such that
\[
 \per(E_N)=4+\pi/8,\qquad
 \cH^1(\partial E_N)=4+\pi/8+N/2.
\]
The limiting uniform errors at the topological scale tend to $1/2$ as
$N\to\infty$. The Ahlfors constants may depend on $N$.
\end{theorem}

\begin{proof}
First take $N=1$. Let $Q=[0,1]^2$ and $S=[1/4,3/4]\times\{1/2\}$.
For each $j\ge1$ write $j=2^m+k$ with $0\le k<2^m$. Set
\[
 x_j=\tfrac14+(2k+1)2^{-m-2},\qquad r_j=2^{-j-4}.
\]
The $x_j$ enumerate the successive dyadic midpoints of $[1/4,3/4]$
and are dense there. For $i<j$ both points lie on the grid of
spacing $2^{-m-2}$ starting at $1/4$. They are distinct, since new
midpoints have odd grid index and earlier levels have even index.
As $2m\le 2^m\le j$, we have
\[
 4r_i r_j=2^{-i-j-6}<2^{-2m-4}\le(x_i-x_j)^2 .
\]
Let $B_j$ be the open disk centered at $(x_j,1/2+r_j)$ with radius $r_j$.
Each disk is tangent to $S$ from above. The difference between the squared
center distance and $(r_i+r_j)^2$ is
$(x_i-x_j)^2-4r_ir_j>0$, so the closures are disjoint. All the disks lie
in the interior of $Q$. Define
\[
             E=E_1=Q\setminus\bigcup_{j\ge1} B_j .
\]
It is compact and contains the lower half of $Q$. Since $r_j\to0$, the
only possible limits of points on distinct circles lie on $S$. Conversely
every point on $S$ is approached by tangencies. It follows that
\[
       \partial E=\partial Q\cup S\cup\bigcup_{j\ge1}\partial B_j .
\]
Every boundary point is a limit of interior points of $E$. On $S$ one
approaches from below, on a circle off $S$ one uses its locally isolated
exterior, and near $\partial Q$ there is a strip free of holes.
Thus $E=\overline{\operatorname{int} E}$.

The circles meet $S$ in only countably many points in total. Moreover
$\ind_E=\ind_Q-\sum_j\ind_{B_j}$ in $L^1$. The series of distributional
derivatives converges in total variation since $\sum_jr_j<\infty$.
The square and circle measures are mutually singular, so their variation
masses add. In particular no derivative measure is left on the segment.
We obtain
\begin{equation}\label{eq:gap}
 L=\cH^1(\partial E)=P+\tfrac12,\qquad
 P=4+2\pi\sum_jr_j=4+\pi/8 .
\end{equation}

We verify both Ahlfors bounds for $x\in\partial E$ and
$0<r\le\operatorname{diam}\partial E$. The four sides and $S$ contribute
at most $10r$ in $B(x,r)$. Circles of radius at most $r$ have total length
at most $4\pi r$ by geometric decay. For every larger circle meeting the
ball, move a point of intersection inward along its radius by $r/2$.
The open disk of radius $r/2$ about the resulting point lies in the
corresponding hole and in $B(x,2r)$. These disks are disjoint, so at most
$16$ large circles meet the ball. Each contributes at most $\pi r$ since
the arc subtends at most a semicircle and its chord has length at most
$2r$.

For the lower bound a point on a side or on $S$ has an incident straight
segment of length at least $1/4$. This gives a constant times $r$ over
the stated range. At a point of a circle of radius $r_j$, an arc of
length $\min(r,\pi r_j)$ starting there lies in the ball up to endpoints.
This suffices if $r\le4r_j$. Otherwise the tangency is within $r/2$ of $x$
and $S$ supplies the bound. For radii exceeding the diameter and at most
$L$ the full boundary is counted. Thus the lower bound also meets
\cite[Definition~3.3]{CG}. By \cref{cor:gaussian} and \eqref{eq:gap} the limiting error is
$\mathcal E(1+1/(2P))$, approximately $0.02606$.

Finally use $N$ parallel segments of length $1/2$ at heights $j/(N+1)$,
$1\le j\le N$. In each row use the same abscissae and divide every
radius by $N$. Each row lies within height $1/(16N)$ above its segment,
so different rows fit in disjoint strips. The estimates apply row by row.
The total sum of the radii is still $1/16$, while the excess length is
$N/2$. The ratio $L/P$ is therefore unbounded. For $c\to\infty$,
$\mathcal E(c)\le1/2$ by symmetry and monotonicity, and testing
$s=c^{-1/2}$ gives $\mathcal E(c)\to1/2$.
\end{proof}

\clearpage
\section*{Methodology and formal verification}
The initial draft reports using OpenAI ChatGPT for proof development,
literature searches, writing and review, and Python for elementary
geometry checks. The present revision used OpenAI Codex (GPT-6) for
literature comparison, the extensions to general windows and test
functions, proof review, writing, typesetting and Lean formalization.
AI systems generated most of the mathematical text.
No independent human review is claimed here.

The accompanying Lean~4 project takes a finite positive volume set
with a finite perimeter measure and unit normal satisfying the distributional
Gauss--Green identity. It derives the finite-shift formula and the bound
in \cref{lem:shifts}. From a normalized $L^2$ window it constructs the
localization operator and its ordered spectrum. In the namespace
\texttt{Plunge.PerimeterSet}, \texttt{laws} gives the profile, counts
and trace asymptotics, \texttt{variance\_extended} includes infinite
limits, and \texttt{C1\_criterion} proves necessity and sufficiency.
The project also checks the analytic examples and the geometric and
spectral conclusions of \cref{th:counter}.

Lean uses explicit Fourier and shear coordinates for directional laws.
It treats a metaplectic implementer by its unitary Weyl covariance.
The identification of the perimeter measure with Hausdorff measure on
the reduced boundary and the general metaplectic representation theorem
remain background results from \cite{AFP,Folland}. The accompanying
guide lists the precise statements, proof conventions and audit commands.

\end{document}